\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Minimum hulls of octagon animals]{The minimum convex hull of a connected\\ arrangement of regular octagons}
\begin{abstract}
Let $m_8(n)$ denote the minimum area of the convex hull of $n$
edge-connected regular octagons with disjoint interiors, measured
in octagon areas. We prove
\[
 m_8(n)=\frac{3+\sqrt2}{4}\,n+O(n^{2/3})
\]
and give a lower bound with a positive term of order $\sqrt n$.
The linear coefficient is the reciprocal of the optimal translative
packing density. It is attained in the limit even when the entire
contact graph is required to be a path. Two successive solutions
of a Pell equation give strictly separated rows and an explicit
chain joining their ends. A shear keeps the cost of connecting
the rows sublinear.
\end{abstract}
\maketitle

\section{Introduction}
How much empty area must a connected arrangement of regular
octagons enclose in its convex hull? The minimum problem for
regular polygon animals occurs in \cite[II.10]{K}, following
Harborth and J\"ager \cite{HJ} and the authors of the enumeration study \cite{KK}.
Here a cell is a closed regular octagon. Interiors are disjoint,
and the graph joining cells which share a whole side must be
connected. The construction below also satisfies the stricter
condition that any two cells which meet share a whole side.

Normalize the apothem to $1/2$. We can take all the cells to be
translates of
\[
 K=\tfrac12 B,\qquad
 B=\{(x,y): |x|\le1,\ |y|\le1,\ |x|+|y|\le\sqrt2\}.
\]
Indeed, the position across a given side is unique, and the
opposite side is parallel. Connectivity propagates the orientation.
Write
\[
 A=|K|=2(\sqrt2-1),\qquad D=\sqrt2-\tfrac12 .
\]
The area notation $|\cdot|$ refers to Euclidean area on sets.
The interiors of two translates intersect precisely when their
centre difference lies in the interior of $B$. The eight unit
vectors at multiples of $45^\circ$ are the steps across full sides.

\begin{theorem}\label{main}
For positive absolute constants $c,C$ and every $n\ge1$,
\[
 Dn+c\sqrt n-C\ \le\ A m_8(n)\ \le\ Dn+C n^{2/3}.
\]
The same bounds hold if we require a path of whole-side contacts
with all other pairs disjoint.
\end{theorem}

The quotient $D/A=(3+\sqrt2)/4$ is about $1.10355$.
The packing with generators $(1,0)$ and $(1/2,D)$ makes the
constant plausible. Its successive horizontal rows have precisely
the stagger needed to pack closely. But its graph of whole-side
contacts consists of separate lines. There is a further arithmetic
obstruction to simply joining two such rows around their ends.
Every horizontal component of a sum of allowed steps belongs to
$\mathbb Z+(\sqrt2/2)\mathbb Z$, which excludes the required
half-integer. We shall perturb both coordinates, using different
approximations for each. The resulting gap between rows is
strictly positive. We make no priority claim concerning the
results of \cite{HJ}, which we know through the discussion in
\cite{K}.

\section{The finite packing lower bound}
We include a calculation of the lattice constant to fix the
normalization in the application of Oler's inequality. A lattice
is admissible for $B$ if no nonzero lattice vector belongs to the
interior of $B$. Its determinant is the area of a fundamental
parallelogram.

\begin{lemma}\label{critical}
The least determinant of an admissible lattice for $B$ is $D$.
\end{lemma}
\begin{proof}
The two generators given above work. For consecutive rows the
horizontal separation is at least $1/2$, and for more distant
rows the vertical separation exceeds one.

Suppose the determinant is less than $D$. Choose a shortest
nonzero vector in the norm with unit ball $B$. By symmetry it is
$u=s(1,t)$ where $s\ge1$ and $0\le t\le\sqrt2-1$. The Euclidean
length of every nonzero lattice vector is at least $s$ since
$B$ contains the Euclidean unit disk. Disks of radius $s/2$
around the lattice points therefore have disjoint interiors,
so $\pi s^2/4<D$ and $s<11/10$. The vector $u$ is primitive,
hence extends to a basis $u,v$ of positive determinant $sd$.
The points $v+\mathbb Zu$ lie on $y=d+tx$ with horizontal
spacing $s$.

Ignoring the right wall $x=1$, the chord extends from $x=0$
through horizontal distances
\[
 L=\min\left(1,\frac{\sqrt2-d}{1-t}\right),\qquad
 R=\min\left(\frac{\sqrt2-d}{1+t},\frac{1-d}{t}\right),
\]
where the last quotient is omitted for $t=0$. On the left, even
if $y$ becomes negative, $|x|+|y|\le1+t\le\sqrt2$ there.
On the right the first quotient can exceed one when $d$ is
small. In that case the actual distance is one and the left
distance is also one. Thus we may assume $R\le1$ in these
formulas.

We show $L+R>s$. If $L=1$, this follows from $R>1/10$ since
$d<D<13/14$ and $t<3/7$. Otherwise put $\eta=D-d$. We have
\[
 \eta>D(1-1/s)\ge (s-1)/2.
\]
If the right end lies on a diagonal side, the sum is
$2(\sqrt2-d)/(1-t^2)\ge1+2\eta>s$. In the remaining case,
\[
 L+R=\frac{1/2}{1-t}+\frac{1-D}{t}
      +\frac{\eta}{t(1-t)}
 \ \ge\ \left(\sqrt{1/2}+\sqrt{1-D}\right)^2+4\eta
 =1+4\eta .
\]
In every case the open chord contains a lattice point, contrary
to admissibility.
\end{proof}

Let $P$ be the hull of the centres, $p$ its Euclidean perimeter
and $p_B$ its perimeter in the norm with unit ball $B$.
Oler's inequality \cite[Theorem 1]{O}, with separation one and
Lemma~\ref{critical}, gives
\[
 n\le |P|/D+p_B/2+1\le |P|/D+p/2+1 .
\]
For a segment use twice its length. The inequality then follows
directly by ordering the centres along the segment, and a point
causes no difficulty. The hull of the cells is $P+K$. In the
mixed area formula each edge of $P$ contributes its length times
the support function of $K$ in its outward unit normal, at least
half its length. Equivalently, use monotonicity of mixed area
and the disk of radius $1/2$ inside $K$. Hence
\begin{equation}\label{finite}
 |P+K|\ge |P|+p/2+A\ge D(n-1)+A+(1-D)p/2.
\end{equation}
Both coordinate widths of $P+K$ are at most $1+p/2$.
As $|P+K|\ge nA$, we obtain the lower bound in
Theorem~\ref{main} with $c=(1-D)\sqrt A$.

\section{A stagger compatible with whole sides}
For $j\ge1$ define positive integers $a_j,b_j$ by
\[
 a_j+2b_j\sqrt2=(3+2\sqrt2)^j,\qquad
 e_j=\frac{a_j-2b_j\sqrt2}{2}=\frac{(3-2\sqrt2)^j}{2}.
\]
Thus $a_j$ is odd, $a_j^2-8b_j^2=1$ and $e_j=O(1/b_j)$.
Fix $j\ge2$ and abbreviate
\[
 b=b_j,\quad m=b_{j+1},\quad p_0=(a_j-1)/2,\quad
 h=D+e_j=p_0-(b-1)\sqrt2 .
\]
We have $D<h<1$, $m=a_j+3b=O(b)$ and
$\{m\sqrt2\}=1/2-e_{j+1}$, where braces denote fractional part.

\begin{lemma}\label{rows}
Let $L$ be any positive number congruent to $m\sqrt2$ modulo
one. The rows
\[
 \{(i-qL,qh):i\in\mathbb Z\},\qquad q\in\mathbb Z,
\]
give a packing in which distinct rows have no contacts.
\end{lemma}
\begin{proof}
For consecutive rows, the sum of the absolute coordinate
differences is at least
\[
 (1/2-e_{j+1})+h=\sqrt2+e_j-e_{j+1}>\sqrt2.
\]
Two rows further apart have vertical distance at least $2h>1$.
\end{proof}

The use of consecutive approximants leaves a small positive
clearance while keeping the required connector short. For example
$j=2$ gives $b=6$, $m=35$, $h=8-5\sqrt2$ and stagger
$35\sqrt2-49$. The height exceeds $D$ by less than $0.015$.

\section{Joining two rows}
Write $E,N,S$ for unit steps east, north and south, and put
$U=(r,r)$, $V=(r,-r)$ with $r=1/\sqrt2$. Words are read from
left to right. Set
\[
 k=2b-2,\quad \ell=m-b+1,\quad
 d_i=\lfloor ir\rfloor-\lfloor(i-1)r\rfloor\quad(1\le i\le k).
\]
Each $d_i$ is zero or one. We choose the following horizontal
displacement and word:
\begin{equation}\label{word}
 L=m\sqrt2+2k,\qquad
 N^2(UV)^\ell\left(\prod_{i=1}^{k} U E S^{d_i} E\right) S^3 .
\end{equation}

\begin{lemma}\label{join}
Starting at $(0,h)$, the word \eqref{word} ends at $(L,0)$.
Its intermediate centres satisfy $0\le x\le L$, $1\le y<5$.
It joins the two horizontal rows ending at those points and
extending left, with no contacts other than successive steps
along the resulting path.
\end{lemma}
\begin{proof}
There are $2\ell+k=2m$ diagonal steps, giving the required
horizontal displacement. After the initial rise and each pair
$UV$ the height is $h+2$. After the $i$th factor in the product
the height is $h+2+\{ir\}$. Within a factor the extra rise is
at most $r$. Since $kr=(b-1)\sqrt2=p_0-h$, the last height
before $S^3$ is exactly three. This also proves the stated
bounds on the intermediate centres.

Any subword containing two steps with positive horizontal
component has horizontal displacement at least $2r>1$.
A purely vertical subword of length at least two has vertical
displacement of magnitude at least two. If there is just one
east step and otherwise vertical steps, those vertical steps
all have the same sense by \eqref{word}, so for length at least
two the sum of absolute components is at least two. For a lone
diagonal step accompanied only by vertical steps, the only
possibility is an initial northward rise followed by $U$.
Its vertical displacement is greater than one. This exhausts
the subwords of length at least two.

Every intermediate centre has vertical distance at least one
from the lower row, with equality only at $(L,1)$.
The upper row extends left from zero. Centres on the initial
vertical rise meet this row only at the intended first step.
The first $U$ ends more than two units above the upper row,
and all later centres have $x>1$. These observations together
with Lemma~\ref{rows} prove the assertion.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.146cm,y=.146cm]
\newcommand{\cell}[3]{\begin{scope}[shift={({#1},{#2})}]
\draw[thin,fill=#3] (0.5,.2071)--(.2071,.5)--(-.2071,.5)--(-.5,.2071)--(-.5,-.2071)--(-.2071,-.5)--(.2071,-.5)--(.5,-.2071)--cycle;
\end{scope}}
\pgfmathsetmacro{\htop}{8-5*sqrt(2)}
\pgfmathsetmacro{\dist}{35*sqrt(2)+20}
\foreach \i in {-4,...,0}{\cell{\i}{\htop}{gray!25}}
\foreach \i in {-74,...,0}{\cell{\dist+\i}{0}{gray!25}}
\foreach \i in {1,2}{\cell{0}{\htop+\i}{blue!18}}
\foreach \i in {1,...,60}{\cell{\i/sqrt(2)}{\htop+2+mod(\i,2)/sqrt(2)}{blue!18}}
\foreach \i in {1,...,10}{
\pgfmathsetmacro{\xx}{(60+\i)/sqrt(2)+2*\i-2}
\pgfmathsetmacro{\yy}{\htop+2+\i/sqrt(2)-floor((\i-1)/sqrt(2))}
\pgfmathsetmacro{\zz}{\htop+2+\i/sqrt(2)-floor(\i/sqrt(2))}
\cell{\xx}{\yy}{blue!18}
\cell{\xx+1}{\yy}{blue!18}
\cell{\xx+1}{\zz}{blue!18}
\cell{\xx+2}{\zz}{blue!18}}
\foreach \i in {1,2}{\cell{\dist}{\i}{blue!18}}
\end{tikzpicture}
\caption{The right connector for $j=2$, drawn to scale. Thirty
pairs $UV$ precede ten factors which keep the height bounded.
The grey rows continue to the left.}
\label{fig}
\end{figure}

\section{A single path and its hull}
Choose integers $R\ge2$ and $w\ge1$. Take the $R$ rows
\[
 (i-qL,qh),\qquad 0\le i\le w,\quad 0\le q<R ,
\]
with integral indices. For every even $q<R-1$ join rows $q+1$
and $q$ on the right by translating Lemma~\ref{join}.
For odd $q<R-1$ join them on the left by a half-turn of the same
connector. In each case the endpoints are already present.

We check that this gives exactly a path when $w>14L+2$.
Translate a right connector as in Lemma~\ref{join}. Rows above
its two rows end at $x\le-L$, and rows below them have $y\le-h$.
Neither group can meet its intermediate cells. Two different
right connectors have horizontal intervals separated by at least
$L$. A half-turn gives the same assertions on the left.
For opposite sides, use the area-preserving coordinates
\[
 z=x+(L/h)y,\qquad y=y .
\]
The rows satisfy $0\le z\le w$. A right connector starts at
$z=w$, and its centres lie within $7L$ of this value since
$0\le x\le L$ and $0\le y<5$ in the local coordinates.
In fact they have $z\ge w$ since intermediate heights exceed
$h$. Likewise the left connectors have $-7L\le z\le0$.
A vector in $B$ changes $z$ by at most $1+L/h$, so opposite
connectors are disjoint. Each interior row now has one connector
at each end. Following the rows in order visits every cell once.

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
Choose $R=\lceil n^{1/3}\rceil$, $w=\lceil n/R\rceil$ and
take the least $j\ge2$ with $b_j\ge R$. Since $b_{j+1}/b_j$
is bounded, $L=O(R)$, $e_j=O(1/R)$ and $w>14L+2$ for all
sufficiently large $n$. The rows already contain at least $n$
cells. Following the path up to its $n$th cell gives an animal
of the required size, with no increase in hull area.

In the sheared coordinates the centres lie between $z=-7L$
and $z=w+7L$, and between $y=-5$ and $y=(R-1)h+5$.
Adding $K$ increases the two widths by at most $1+L/h$ and
one, respectively. The whole hull is therefore contained in
a parallelogram of area at most
\[
 (w+O(L))(Rh+O(1))=Dn+O(n/R+w+LR)=Dn+O(n^{2/3}).
\]
Increasing the absolute constant covers the finitely many
smaller $n$, for which a straight row suffices.
\end{proof}

\section{The cost of the shear}
There is an obstruction to improving the exponent simply by
choosing better approximants in this construction. We record it
for a class of paths with straight rows. Measure the excess in
Euclidean area by $F=|P+K|-Dn$.

\begin{theorem}\label{restricted}
Fix $J\ge1$. Suppose an animal contains the $R$ rows
$(i-qL,qh)$ with $0\le i\le w$, $0\le q<R$, where $R\ge2$,
$L\ge1$, $D\le h\le1$ and $w\ge L+1$. Assume it has at most
$JRL$ additional cells and that the ends on the same side of
some two consecutive rows are joined by at most $JL$ steps
across whole sides. Then
\[
 F\ge c_J n^{2/3}-C_J
\]
for positive constants depending only on $J$.
\end{theorem}
\begin{proof}
Put $T=F+1$. The two extreme rows show that the diameter of
$P$ is at least $w+(R-1)L$. Thus \eqref{finite} gives
\[
 T\ge (1-D)(w+RL/2).
\]
The short joining path forces $h=u+v\sqrt2/2$ for integers $u,v$
of absolute value at most $JL$. Consequently
\[
 4(h-D)(u+1/2-(v-2)\sqrt2/2)=(2u+1)^2-2(v-2)^2
\]
is an odd integer. The second factor on the left, apart from
the factor four, is $O_J(L)$ in absolute value. This gives
$h-D\gg_J 1/L$.

The rows span a parallelogram of area $w(R-1)h$ and
$wR\le n\le wR+R+JRL$. Subtracting $Dn$ therefore gives
\[
 F\ge wR(h-D)-w-D(R+JRL).
\]
As $w+RL=O(T)$ we obtain $wR/L=O_J(T)$.
Multiplication of the three bounds for $w$, $RL$ and $wR/L$
gives $(wR)^2=O_J(T^3)$. Finally $n=O_J(wR)$, proving
the result.
\end{proof}

Before taking a prefix, our construction satisfies the hypotheses
with an absolute $J$, by counting letters in \eqref{word}.
Thus the exponent is sharp for these complete arrangements.
The theorem does not restrict animals with a different pattern
of connections or with no such system of straight rows.

The gap between the exponents $1/2$ and $2/3$ remains.
Equation~\eqref{finite} shows that a construction with error
$O(\sqrt n)$ must have centre diameter $O(\sqrt n)$. In our
construction, decreasing the row spacing error forces a longer
connector. The shear saves the area which a rectangular bounding
box would lose at the two ends, but the enlargement by $K$ still
costs order $LR$ in the estimate.

\medskip
\noindent\textit{Formal verification.}
The file \texttt{Item21Packing.lean} verifies the chord
inequalities before clipping the right endpoint at one, the
boundary-term algebra, the Pell recurrence identities and
the strict gap estimate between adjacent rows. The lattice,
packing and path arguments are given here by hand.

\end{document}